\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\eX}{\mathsf e}
\newcommand{\dist}{\operatorname{dist}}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Lipschitz extension and the L1 distortion of the dual}}
\title{Lipschitz extension and the $L_1$ distortion of the dual}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
Every Lipschitz map from a subset of an $n$-dimensional real normed
space $X$ into a Banach space extends to all of $X$ with loss at most
$C\sqrt n\,c_{L_1}(X^*)$, where $C$ is universal.
This proves Naor's Conjecture~60.
We construct a probability density on a zonotope by applying the
arctangent to coordinates in a weighted frame. In the resulting
coordinates a single trace estimate controls all directional
derivatives of the density in $L_1$, independently of the number of
generators. A second proof combines a product density
with the linear-size sparsification theorem of Reis and Rothvoss.
\end{abstract}

\section{Introduction}
All spaces are real. For a normed space $X$ write $\eX(X)$ for the
infimum of $K\ge1$ such that every $1$-Lipschitz map from any
$A\subseteq X$ to any Banach space $Z$ has a $K$-Lipschitz extension
to $X$. Write $c_{L_1}(X^*)$ for the infimum of $D\ge1$ for which
some map $\varphi:X^*\to L_1([0,1])$ and some $\lambda>0$ satisfy
\begin{equation}\label{eq:metric}
 \lambda\|u-v\|_{X^*}\le\|\varphi(u)-\varphi(v)\|_1
       \le D\lambda\|u-v\|_{X^*}\qquad(u,v\in X^*).
\end{equation}
No linearity is assumed in \eqref{eq:metric}.

\begin{theorem}\label{thm:main}
For every integer $n\ge1$ and every $n$-dimensional normed space $X$,
\[
 \eX(X)\le 1080\, c_{L_1}(X^*)\sqrt n .
\]
\end{theorem}

This is Conjecture~60 of Naor \cite[p.~32]{Naor}. In particular it
replaces the Euclidean Banach--Mazur distance in \cite[(23)]{Naor}
by the $L_1$ distortion of the dual. We make no attempt to optimize
the numerical constant. At any loss strictly above the displayed
bound, our construction provides a linear extension operator on the
data, and for $A\ne\varnothing$ its values belong to the closed convex
hull of the prescribed values.

The geometric part is a translation estimate on zonotopes. For a
probability measure $\mu$ we write $\tau_h\mu$ for the law of $Y+h$
when $Y$ has law $\mu$, and use the total variation norm
$\|\sigma\|_{\TV}=\sup_{|g|\le1}|\int g\,d\sigma|$, with Borel tests.
For a density this norm is the full $L_1$ norm. A kernel supported
in the unit ball, with $\|\tau_h\mu-\mu\|_{\TV}\le L\|h\|$, gives
an extension with loss $O(L)$. Section~\ref{sec:transfer} proves this
by interpolating at fixed scales, so that it suffices to estimate
translations alone.

Section~\ref{sec:kernel} constructs the kernel directly. The
change of variables is chosen so that the gradient of a potential
on its image is the inverse map. Integration by parts then controls
the second moment of the gradient by the average trace of the
inverse differential. The frame identity makes this estimate close. Section~\ref{sec:reduction} passes
from \eqref{eq:metric} to finite zonotopes. The argument through
Theorem~\ref{thm:main} is self-contained apart from standard facts of
analysis and linear algebra. Section~\ref{sec:sparse-kernel} gives
a second construction using \cite{RR}.

\section{From translations to extensions}\label{sec:transfer}

\begin{lemma}\label{lem:extension}
Let $X$ be a finite-dimensional normed space and $L\ge1$.
Suppose that a Borel probability $\mu$ supported in its closed
unit ball $B_X$ satisfies
\begin{equation}\label{eq:tv}
 \|\tau_h\mu-\mu\|_{\TV}\le L\|h\|_X \qquad(h\in X).
\end{equation}
Then $\eX(X)\le270L$.
\end{lemma}

\begin{proof}
Fix $A\subseteq X$ and a $1$-Lipschitz map $f:A\to Z$, with $Z$
Banach. For $A=\varnothing$ take the zero extension. Otherwise
extend $f$ first to $\overline A$ by continuity, and set
$d(x)=\dist(x,A)$. Choose a Borel map $a:X\to\overline A$
with $a(x)=x$ on $\overline A$ and $\|a(x)-x\|\le2d(x)$.
Off $\overline A$ use the first point of a fixed countable dense
sequence in $A$ satisfying the inequality. Thus $b=f\circ a$
is Borel, has separable range and satisfies
\begin{equation}\label{eq:near}
 \|b(x)-b(y)\|\le 2d(x)+\|x-y\|+2d(y).
\end{equation}
In particular it is bounded on bounded sets.

For $t>0$ let $\mu_{x,t}$ be the law of $x+tY$, where $Y$ has law
$\mu$. By \eqref{eq:tv},
\[
 \|\mu_{x,t}-\mu_{y,t}\|_{\TV}\le L\|x-y\|/t.
\]
For $d>0$ and $t=2^j$, $j\in\mathbb Z$, set
\[
 w_t(d)=\max\{0,\min\{2d/t-1,\,2-d/t\}\}.
\]
These weights sum to one. Indeed for $r\le d<2r$ with $r$ dyadic
only $r,2r$ can contribute, with weights $2-d/r$ and $d/r-1$.
Each weight is $2/t$-Lipschitz and positive only if $d/2<t<2d$.
For $x\notin\overline A$ put
\[
 \nu_x=\sum_{t\ \mathrm{dyadic}} w_t(d(x))\mu_{x,t},
 \qquad F(x)=\int b(z)\,d\nu_x(z).
\]
On $\overline A$ take $\nu_x$ to be the point mass at $x$ and
$F(x)=b(x)$. These Bochner integrals exist since $\nu_x$ is
supported in the closed ball of radius $2d(x)$ about $x$.
In particular \eqref{eq:near} gives
$\|F(x)-b(x)\|\le10d(x)$.

Take distinct $x,y$, write $\rho=\|x-y\|$, and suppose
$d=d(x)\le d(y)\le d+\rho$. If $\rho\ge d/2$, \eqref{eq:near} gives
\[
 \|F(x)-F(y)\|\le 12(d+d(y))+\rho\le61\rho .
\]
If $\rho<d/2$, the union of the two sets of active scales has at
most four members and all exceed $d/2$. By first moving the centre
and then changing the weights we obtain
\begin{align*}
 \|\nu_x-\nu_y\|_{\TV}
 &\le \sum_t w_t(d)L\rho/t+\sum_t|w_t(d)-w_t(d(y))|\\
 &\le (2L+16)\rho/d.
\end{align*}
On either support $\|z-x\|\le\rho+2d(y)\le7d/2$ and
$d(z)\le9d/2$, so $\|b(z)-b(x)\|\le15d$.
Subtracting $b(x)$ in both integrals bounds $\|F(x)-F(y)\|$ by
$15(2L+16)\rho\le270L\rho$. All choices preceding the integration
are independent of $f$. Averaging and taking limits preserve
linearity in $f$ and the stated closed convex hull property.
\end{proof}

\section{A compactly supported density on a zonotope}\label{sec:kernel}

Write $|\cdot|$ for Euclidean length and $\|\cdot\|_K$ for the norm
whose closed unit ball is a centrally symmetric convex body $K$
centred at zero. The sum of the
segments below denotes their Minkowski sum.

\begin{lemma}\label{lem:zonotope-kernel}
Let $K=\sum_{i=1}^m[-a_i,a_i]$ be a full-dimensional zonotope in
$\mathbb R^n$, $n\ge 1$. There is a nonnegative $C^1$ function
$p$ supported in $K$ with $\int_{\mathbb R^n}p(x)\,dx=1$ and
\[
 \int_{\mathbb R^n}|p(x-h)-p(x)|\,dx
 \le 4\sqrt n\,\|h\|_K\qquad(h\in\mathbb R^n).
\]
\end{lemma}

\begin{proof}
\textit{Choice of coordinates.}
The assertion is invariant under invertible linear maps by change of
variables. Discard zero generators. We justify the Lewis normalization
\begin{equation}\label{eq:g-frame}
 K=\sum_{i=1}^m c_i[-u_i,u_i],\qquad
 |u_i|=1,\quad c_i>0,\quad \sum_i c_i u_i u_i^T=I_n.
\end{equation}
Maximize $|\det Q|$ over real $n$ by $n$ matrices $Q$ satisfying
$\sum_i |Q a_i|\le n$. The constraint set is compact since the
$a_i$ span, and some invertible matrix is feasible. Thus a maximizer
$Q$ is invertible, with $\sum_i|Qa_i|=n$ by rescaling. Put
$c_i=|Qa_i|$ and $u_i=Qa_i/c_i$. For any real $n$ by $n$ matrix $E$
the function
\[
 s\longmapsto
 \log|\det((I_n+sE)Q)|-n\log\left(\sum_i|(I_n+sE)Qa_i|\right)
\]
has a local maximum at zero by rescaling to the constraint. Its derivative
there is $\operatorname{tr} E-\sum_i c_i u_i^T E u_i$. Vanishing for
every $E$ proves \eqref{eq:g-frame} after replacing $K$ by $QK$.
Taking traces yields $\sum_i c_i=n$.

\medskip
\noindent\textit{The change of variables.}
For $y\in\R^n$ write $s_i=\langle y,u_i\rangle$ and set
\begin{equation}\label{eq:T}
 T(y)=\sum_i c_i\arctan(s_i)\,u_i,\qquad
 M=\mathrm DT(y)=\sum_i\frac{c_i}{1+s_i^2}u_i u_i^T .
\end{equation}
The image $\Omega$ of $T$ lies in $(\pi/2)K$. The differential
is positive definite by \eqref{eq:g-frame}. Hence $T$ is injective,
as is seen by integrating the differential along a segment and
taking the inner product with the segment direction. The inverse
function theorem shows that $\Omega$ is open and that the inverse
$y=y(x)$ on $\Omega$ is smooth, with $\mathrm Dy(x)=M^{-1}$.

On $\Omega$ define
\[
 W(T(y))=\tfrac12\sum_i c_i\log(1+s_i^2).
\]
The gradient in $y$ of the right hand side is $My$.
Since $M$ is symmetric and invertible, this gives
\begin{equation}\label{eq:inverse}
 \nabla W(x)=y(x),\qquad
 \langle x,y(x)\rangle=\sum_i c_i s_i\arctan(s_i)\ge W(x).
\end{equation}
The inequality follows by integrating $\arctan(t)$ from $0$ to
$s_i$, which gives $s_i\arctan(s_i)-\frac12\log(1+s_i^2)\ge0$.
Every finite sublevel set of $W$ is compact in $\Omega$. Indeed
the corresponding closed set of $y$ has all $s_i$ bounded and hence
$|y|^2=\sum_i c_i s_i^2$ bounded. Its image under $T$ is compact.

\medskip
\noindent\textit{Bounds for the inverse differential.}
For any representation $v=\sum_i c_i z_i u_i$ we have
\begin{equation}\label{eq:compression}
 v^TM^{-1}v\le\sum_i c_i(1+s_i^2)z_i^2 .
\end{equation}
Indeed weighted Cauchy--Schwarz gives
$\langle v,w\rangle^2\le(w^TMw)\sum_i c_i(1+s_i^2)z_i^2$,
and we can take $w=M^{-1}v$.
For $v\in K$ choose $|z_i|\le1$. For each Euclidean coordinate
vector $e_j$ use $z_i=\langle e_j,u_i\rangle$ by
\eqref{eq:g-frame}, then sum over $j$. The two bounds are
\begin{equation}\label{eq:two}
 v^TM^{-1}v\le n+|y|^2\quad(v\in K),\qquad
 \operatorname{tr}(M^{-1})\le n+|y|^2 .
\end{equation}
In particular, summing over the coordinate directions in the
second bound has cost no additional factor of $n$.

\medskip
\noindent\textit{The density.}
Write $r_+=\max\{r,0\}$ and set on $\Omega$
\[
 P=(1-W/n)_+^{2n},\qquad Q=(1-W/n)_+^{2n-1}.
\]
Both vanish outside a compact subset of $\Omega$. Extend by zero
off $\Omega$, so that $P$ is $C^1$ even for $n=1$, and put
$I=\int P>0$, since $W(0)=0$. By \eqref{eq:inverse},
\[
 0\le P\le Q,\qquad Q-P=QW/n,\qquad \nabla P=-2Qy
 \qquad\text{on }\Omega.
\]
All integrals below are over $\Omega$. The vector fields we
integrate by parts are compactly supported there.

Integrating the divergence of $Px$ and using \eqref{eq:inverse}
gives $2\int QW\le2\int Q\langle x,y\rangle=nI$, so
$\int Q\le 3I/2$.
Next integrate the divergence of $Py$. By \eqref{eq:two},
\[
 2\int Q|y|^2=\int P\operatorname{tr}(M^{-1})
 \le nI+\int P|y|^2\le nI+\int Q|y|^2 .
\]
Thus $\int Q|y|^2\le nI$. For each $v\in K$, integration of
$\partial_v(P\langle v,y\rangle)$ gives
\[
 2\int Q\langle v,y\rangle^2
   =\int P v^TM^{-1}v\le nI+\int P|y|^2\le2nI .
\]
Consequently
\[
 \int |\partial_v P|
 \le2\left(\int Q\right)^{1/2}
       \left(\int Q\langle v,y\rangle^2\right)^{1/2}
 \le \sqrt{6n}\,I .
\]
Let $p$ be the density obtained by dilating the law with density
$P/I$ by the factor $2/\pi$ about zero. It is supported in $K$,
and for $v\in K$ its directional derivative has $L_1$ norm at most
$(\pi/2)\sqrt{6n}\le4\sqrt n$. Integration along segments, followed
by translation invariance of Lebesgue measure, proves the lemma.
\end{proof}

\section{Passing from the dual to a zonotope}\label{sec:reduction}

We include the finite-dimensional reduction so that neither
differentiability of Lipschitz maps into $L_1$ nor attainment of the
optimal distortion is needed.

\begin{lemma}\label{lem:linear}
Suppose $1\le n=\dim X<\infty$ and \eqref{eq:metric} holds.
For each $\varepsilon>0$ there are a positive integer $N$ and
a linear map $B:X^*\to\ell_1^N$ such that
\[
 \|v\|_{X^*}\le\|Bv\|_1\le(1+\varepsilon)D\|v\|_{X^*}
 \qquad(v\in X^*).
\]
\end{lemma}

\begin{proof}
Write $E=X^*$ and divide $\varphi$ by $\lambda$. Fix
$0<\delta<1/4$ sufficiently small that
$(D+\delta)/(1-3\delta)\le(1+\varepsilon)D$.
Convolve $\varphi$ on $E$ with a smooth nonnegative probability
density supported in $(\delta/(2D))B_E$ to get $\Phi$.
This is a smooth $L_1$-valued function, by differentiation of the
compactly supported kernel under the integral on each bounded set.
It is $D$-Lipschitz and
$\|\Phi(u)-\varphi(u)\|_1\le\delta/2$ everywhere.

For every $\|v\|_E=1$ and $u\in E$ we have
\[
 1-\delta\le\|\Phi(u+v)-\Phi(u)\|_1
 \le\int_0^1\|\mathrm D\Phi(u+tv)v\|_1\,dt .
\]
Choose $R>0$ so that $(R/(R+1))^n\ge1-\delta$.
Integrate in $u$ over $R B_E$. Since $R B_E+tv\subseteq Q=(R+1)B_E$,
translation invariance gives
\[
 1-2\delta\le \frac1{|Q|}\int_Q\|\mathrm D\Phi(w)v\|_1\,dw\le D
 \qquad(\|v\|_E=1),
\]
where $|Q|$ denotes Lebesgue volume in fixed coordinates.

Partition $Q$ into finitely many Borel sets $Q_k$ on each of which
the derivative varies by at most $\delta/2$ in operator norm. This is
possible by compactness. In each nonempty cell approximate the
derivative at a representative by a linear map $B_k:E\to L_1$ with
simple function values and operator norm error at most $\delta/2$.
Indeed approximate the images of a fixed basis, using boundedness of
its coordinate functionals. Taking a common finite measurable
partition of $[0,1]$, the resulting simple functions are represented
isometrically in a finite $\ell_1$ space by multiplying their values
by the measures of their cells. Concatenating the blocks
$(|Q_k|/|Q|)B_k$ gives a linear map into some $\ell_1^N$ whose
norm at every unit vector is between $1-3\delta$ and $D+\delta$.
Divide by $1-3\delta$ to obtain $B$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Given any admissible $D$ in \eqref{eq:metric}, use
Lemma~\ref{lem:linear} and put $D'=(1+\varepsilon)D$.
Identify $X^{**}$ with $X$ and consider the zonotope
\[
 K=(D')^{-1}B^*[-1,1]^N\subset X.
\]
Its support function at $v\in X^*$ is $\|Bv\|_1/D'$.
Comparison with the support function $\|v\|_{X^*}$ of $B_X$ and
separation of closed convex sets give
\begin{equation}\label{eq:sandwich}
 (D')^{-1} B_X\subseteq K\subseteq B_X .
\end{equation}
In particular $K$ has full dimension and
$\|h\|_K\le D'\|h\|_X$. The density of
Lemma~\ref{lem:zonotope-kernel} is supported in $B_X$ and satisfies
\eqref{eq:tv} with $L=4D'\sqrt n$.
Lemma~\ref{lem:extension} yields
$\eX(X)\le1080 D'\sqrt n$.
Let $\varepsilon$ tend to zero and take the infimum over $D$.
This family is nonempty since a basis identifies $X^*$ up to
finite distortion with $\ell_1^n$, which embeds isometrically into
$L_1([0,1])$ via disjoint intervals.
\end{proof}

\section{A second proof by sparsification}\label{sec:sparse-kernel}

Here we give an alternative proof of the universal bound in
Theorem~\ref{thm:main} with an unspecified absolute constant. We
first isolate the dependence on the number of generators.

\begin{lemma}\label{lem:cube}
Suppose that for $D_0\ge1$ and a linear map $T:\R^m\to X$,
\[
 D_0^{-1} B_X\subseteq P=T[-1,1]^m\subseteq B_X.
\]
Then $\eX(X)\le540\sqrt{3m}\,D_0$ for $\dim X\ge1$.
\end{lemma}

\begin{proof}
Identify $X$ linearly with $\R^n$. Define
\[
  g(t)=\sqrt{3/2}\,\max\{1-|t|,0\},\qquad
  G(u)=\prod_{i=1}^m g(u_i).
\]
We have $\|g\|_2=\|G\|_2=1$ and $\|g'\|_2^2=3$.
By absolute continuity, Cauchy--Schwarz on the interval between
$t-a$ and $t$, and integration in $t$,
\[
  \|g(\cdot-a)-g\|_2^2\leq 3a^2 \qquad(a\in\mathbb R).
\]
Set $b(a)=\int_{\mathbb R}g(t-a)g(t)\,dt\in[0,1]$.
The inner products of the square roots of the densities factor,
so for $v\in\mathbb R^m$,
\[
  \|G(\cdot-v)-G\|_2^2
  =2\left(1-\prod_{i=1}^m b(v_i)\right)
  \leq 2\sum_{i=1}^m(1-b(v_i))
  \leq 3\|v\|_2^2 .
\]
For the probability $\nu$ with density $G^2$, Cauchy--Schwarz now gives
\[
 \|\tau_v\nu-\nu\|_{\mathrm{TV}}
 \leq \|G(\cdot-v)-G\|_2\,\|G(\cdot-v)+G\|_2
 \leq 2\sqrt{3}\,\|v\|_2 .
\]
Let $\mu=T_\#\nu$. This probability is supported in $P$. For each
$h\in\mathbb R^n$, compactness of the cube gives a lift $Tv=h$ with
$\|v\|_\infty=\|h\|_P$. Since $\tau_h\mu=T_\#(\tau_v\nu)$
and pushforward contracts total variation by the test function definition,
\[
  \|\tau_h\mu-\mu\|_{\mathrm{TV}}
  \leq 2\sqrt{3m}\,\|h\|_P.
\]
This argument chooses a lift separately for each difference $h$.
Thus \eqref{eq:tv} holds with $L=2\sqrt{3m}\,D_0$.
Apply Lemma~\ref{lem:extension}.
\end{proof}

For the map $B:X^*\to\ell_1^N$ in Lemma~\ref{lem:linear}, choose
coordinates on $X^*$. Apply the linear-size sparsification theorem
of Reis and Rothvoss \cite[Theorem~1, p.~3]{RR} to the resulting
$N$ by $n$ matrix with accuracy $1/2$. Upon discarding zero rows,
the rescaled matrix defines $B_0:X^*\to\ell_1^m$ for some
$m\le C_0n$, with $C_0$ universal, and
\[
 \tfrac12\|Bv\|_1\le\|B_0v\|_1\le\tfrac32\|Bv\|_1\qquad(v\in X^*).
\]
Put $D'=(1+\varepsilon)D$ as before.
The support function comparison giving \eqref{eq:sandwich} now
shows that $T=2B_0^*/(3D')$ satisfies Lemma~\ref{lem:cube}
with $D_0=3D'$. Thus
$\eX(X)\le1620\sqrt{3C_0n}\,D'$, and taking the same infima
proves the asserted order bound.

\section*{Scope of formal verification}
The accompanying Lean~4 project proves the assertion of
Conjecture~60 with universal coefficient $16000$. The smaller
coefficient $1080$ in Theorem~\ref{thm:main} is proved above.
The formal proof follows Sections~\ref{sec:transfer}--\ref{sec:reduction},
with a finite weight iteration in place of the determinant maximization.
It uses neither the product-kernel proof nor the sparsification
theorem of \cite{RR}.

Here is the weight iteration in the notation of
Section~\ref{sec:kernel}. Work with the original generators $a_i$.
For $c_i>0$ put $A=\sum_i a_i a_i^T/c_i$ and
$\lambda_i=a_i^T A^{-1}a_i/c_i$. Taking the trace of $A^{-1}A$
gives $\sum_i\lambda_i=n$. Start with all $c_i=1$.
Then $\lambda_i\le c_i$ since $a_i a_i^T\le A$ initially.
Given this inequality, set $c'_i=(c_i+\lambda_i)/2$ and form the
corresponding $A'$. Now $0<c'_i\le c_i$, so $A'\ge A$ and
\[
 a_i^T(A')^{-1}a_i\le a_i^TA^{-1}a_i=c_i\lambda_i\le(c'_i)^2 .
\]
Thus the inequality persists. The excess $\sum_i c_i-n$ halves,
so finitely many steps give $\sum_i c_i\le 2n$. In the coordinates
with generators $A^{-1/2}a_i=c_i u_i$ we then have
$\sum_i c_i u_i u_i^T=I_n$ and $|u_i|\le1$.
These weaker bounds suffice in \eqref{eq:two} with $2n$ replacing
$n$ on the right. The formal proof implements the same estimates
directly using the pairing of $X$ with $X^*$.

In these coordinates $2W(x)\le |y|^2$ follows from
$\log(1+s_i^2)\le s_i^2$. Thus the second divergence calculation
in Section~\ref{sec:kernel}, with the modified trace estimate, gives
\[
 \int Q|y|^2\le2nI,\qquad
 \int(Q-P)=\frac1n\int QW\le I .
\]
The directional calculation gives
$\int Q\langle v,y\rangle^2\le2nI$ for $v\in K$.
Hence $P/I$ has directional derivative of $L_1$ norm at most
$4\sqrt n$ in those directions. Its support lies in $2K$.
The formal proof accounts for the support by halving the averaging
scales. It uses a finite linearization at distortion at most $2D$ and
proves an admissible loss of $16000D\sqrt n$ for every embedding in
\eqref{eq:metric} before taking the infimum.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs, drafted the
manuscript, wrote the Lean code and performed internal AI reviews.
No independent human peer review is claimed.


\begin{thebibliography}{9}
\raggedright

\bibitem{Naor}
A. Naor, \emph{Extension, separation and isomorphic reverse
isoperimetry},
\href{https://arxiv.org/pdf/2112.11523v5}{arXiv:2112.11523v5},
Conjecture~60, p.~32.
See also the
\href{https://ems.press/content/book-files/47359}{EMS edition},
Conjecture~60.

\bibitem{RR}
V. Reis and T. Rothvoss, \emph{Linear-size $\ell_1$ sparsifiers},
\href{https://arxiv.org/pdf/2606.28147v2}{arXiv:2606.28147v2},
2026.

\end{thebibliography}
\end{document}